\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=32mm,right=32mm,top=27mm,bottom=28mm]{geometry}
\usepackage{tikz,needspace}
\usepackage{hyperref}
\hypersetup{hidelinks,
  pdftitle={Problems of Caro on degree congruences and zero-sum Ramsey numbers},
  pdfauthor={Guoqing Wang and Xiangneng Zeng},
  pdfkeywords={degree congruences, zero-sum, zero-sum Ramsey numbers, Davenport constant}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{problem}{Problem}
\newcommand{\D}{\mathsf D}
\newcommand{\dd}{\mathsf d}
\newcommand{\Z}{\mathbb Z}
\newcommand{\G}{\Gamma}
\newcommand{\art}[2]{\href{#1}{\emph{#2}}}

\title[Problems of Caro]{Problems of Caro on degree congruences\\
and zero-sum Ramsey numbers}
\author{Guoqing Wang}
\address{School of Mathematical Sciences, Tiangong University,
Tianjin 300387, P.R. China}
\email{gqwang1979@aliyun.com}
\author{Xiangneng Zeng}
\address{Sino-French Institute of Nuclear Engineering and Technology,\newline
Sun Yat-Sen University, Guangzhou 510275, P.R. China}
\email{zengxneng@mail.sysu.edu.cn}
\date{}
\makeatletter
\renewcommand{\@setkeywords}{\textit{Keywords:}\enspace\@keywords\@addpunct.}
\makeatother

\begin{document}
\begin{abstract}
Let $\G$ be a finite abelian group of exponent $q\ge2$. The zero-sum
Ramsey number $R(G,\G)$ is the least $N$, if it exists, such that every
$\G$-labelling of $E(K_N)$ yields a copy of $G$ whose edge labels
sum to zero. Answering an open problem posed by Y.~Caro for cyclic
groups [\emph{Discrete Math.}
1996], we prove that
$R(G,\G)=n+O_\G(1)$ for every $n$-vertex graph $G$ with
$q\mid |E(G)|$. We determine the optimal additive constants for
large $n$ and for large independence number.

We also answer two questions on ordinary vertex degrees posed by Caro
[\emph{Ars Combin}.
1992]. For every $q\ge3$ and
$t\ge1$, we construct a $q$-connected bipartite graph in which
every subgraph with all degrees congruent to one modulo $q$ omits
at least $t$ vertices. Given $q\ge2$ and an integer $a$, every
graph $G$ of order $n\ge1$ has a subgraph $H$, possibly empty,
with all degrees congruent to $a$ modulo $q$ and
$|E(H)|\ge |E(G)|-(8q-10)(n-1)$.
\end{abstract}
\maketitle

\section{Introduction}

A basic question in zero-sum theory is how long a sequence over a
finite abelian group must be to guarantee a zero-sum subsequence
of prescribed length~\cite{GG,GGZ,GHK,GR}.
The celebrated Erd\H{o}s--Ginzburg--Ziv theorem \cite{EGZ} states
that among any $2q-1$ elements of $C_q=\Z/q\Z$ one can choose $q$
whose sum is zero. When the elements label the edges of a complete
graph, one may further require the chosen edges to form a prescribed
graph. This leads to zero-sum Ramsey theory, which connects zero-sum theory and graph theory.

All graphs are finite and simple. Write $v(G)$ and $e(G)$ for the
numbers of vertices and edges of $G$. For a finite abelian group
$\G$ of exponent $q\ge2$, the \emph{zero-sum Ramsey number}
$R(G,\G)$ is the least $N$, if it exists, such that every labelling
$\lambda\colon E(K_N)\to\G$ admits a copy $G'$ of $G$ with
$$
                     \sum_{e\in E(G')}\lambda(e)=0.
$$
This number exists if and only if $q\mid e(G)$.  Zero-sum Ramsey theory has attracted considerable attention for
more than three decades (see, e.g.,~\cite{AC,BD,CM,CH,KLMS}).
Y.~Caro played a central role in its development through his work
on matchings~\cite{CDelta}, stars~\cite{CStars} and complete
hypergraphs~\cite{CHyper,CBin}. He determined $R(G,C_2)$ for
every graph $G$ with an even number of edges~\cite{C94}.
For cliques, he proved that $R(K_n,C_q)=n+O_q(1)$ whenever
$q\mid\binom n2$~\cite[Theorem~1]{CCliques}. In his survey on
zero-sum Ramsey problems, published in 1996, Caro posed the following
problem.

\begin{problem}[Caro, 1996, {\cite[Problem~3.6(i)]{C96}}]\label{prob:ramsey}
Fix $q\ge2$. As $n\to\infty$, how does $R(G,C_q)$ grow for
graphs $G$ satisfying
$$
 v(G)=n \qquad\text{and}\qquad q\mid e(G)\;?
$$
\end{problem}

For $q=3$, Chi and He~\cite[Theorem~1.2]{CH} proved that
$R(G,C_3)\le n+5$ whenever $n\ge6$ and $3\mid e(G)$.
For finite abelian groups $\G$ with $|\G|\mid e(G)$, Katz, Lian,
Malekshahian and Shapiro~\cite[Theorem~1.2]{KLMS} obtained
$R(G,\G)\le Cn$, where $C$ depends only on the maximum degree of $G$.

Degree congruences arise naturally in this setting. Caro and
Mifsud~\cite[Corollary~11]{CM} proved that $R(F,C_3)\le v(F)+2$
for every forest $F$ of positive order with $3\mid e(F)$, with
equality if all degrees are congruent to one modulo three.
In 1992, Caro~\cite{C92} asked how many vertices or edges a
subgraph can retain when its degrees are prescribed modulo $q$.
We state his two questions for ordinary degrees. Subgraphs may
omit vertices and edges, and $q$-connected means $q$-vertex-connected.

\begin{problem}[Y.~Caro, 1992, {\cite[Question~1]{C92}}]\label{prob:vertices}
Let $q\ge3$. Does every $q$-connected graph $G$ of order $n$
have a subgraph $H$ satisfying
$$
 v(H)\ge n-q \qquad\text{and}\qquad
 d_H(x)\equiv1\pmod q\quad(x\in V(H))\;?
$$
\end{problem}

Caro~\cite[Theorems~2 and~3]{C92} proved that every connected graph of
order $n\ge2$ has a subgraph with all degrees congruent to one modulo
$q$ covering at least $n-1$ vertices for $q=2$ and at least $2n/(q+1)$
vertices for $q\ge3$. For \emph{induced} subgraphs, Caro~\cite{COdd} studied
odd degrees in general graphs, while Caro, Krasikov and Roditty~\cite{CKR}
and Oh~\cite{Oh} studied degrees congruent to one modulo $q$ in trees
and bipartite graphs, respectively.

\begin{problem}[Y.~Caro, 1992, {\cite[Question~2]{C92}}]\label{prob:edges}
Fix $q\ge2$. Does there exist a constant $c_q$ such that for
every $q$-connected graph $G$ of order $n$ and every integer $a$
there is a subgraph $H$, possibly empty, satisfying
$$
 e(H)\ge e(G)-c_qn \qquad\text{and}\qquad
 d_H(x)\equiv a\pmod q\quad(x\in V(H))\;?
$$
\end{problem}

Caro~\cite[Theorems~5 and~6]{C92} bounded the number of edges
lost by a linear function of $n$ for residue zero and for odd
degrees. For residue one modulo $q\ge3$, a linear bound follows
from Scott's proof~\cite[Theorem~1]{Scott} (see also~\cite{Berthe,BCK}).

\Needspace{7\baselineskip}

In this paper, we resolve all three problems. We first give a negative answer to
Problem~\ref{prob:vertices} and a positive answer to
Problem~\ref{prob:edges}, the latter even without the connectivity
assumption.

\begin{theorem}\label{thm:vertices}
For every $q\ge3$ and $t\ge1$ there is a $q$-connected bipartite
graph $G$ such that every subgraph $H$ of $G$ with all degrees
congruent to one modulo $q$ satisfies $v(H)\le v(G)-t$.
\end{theorem}

\begin{theorem}\label{thm:edges}
Let $q\ge2$ and let $a$ be any integer. Every graph $G$ of order
$n\ge1$ has a subgraph $H$, possibly empty, such that
$$
 d_H(x)\equiv a\pmod q\quad(x\in V(H)),\qquad
 e(H)\ge e(G)-(8q-10)(n-1).
$$
\end{theorem}

In Caro's weighted setting~\cite{C92}, the degree of a vertex is the
sum of its incident edge labels modulo $q$. Problem~\ref{prob:edges}
then has a negative answer. If every edge of $K_n$ has label $2$
modulo $4$, all weighted degrees are even in every subgraph, so
prescribing residue one forces the loss of all $\binom n2$ edges.

Our answer to Problem~\ref{prob:ramsey} is that for every fixed $q\ge2$,
$$
 R(G,C_q)=n+O_q(1) \qquad\text{whenever } v(G)=n
 \text{ and } q\mid e(G).
$$
For every finite abelian group $\G$, we determine the optimal
additive constants for graphs of large order and for graphs of
large independence number. Let $A_2(\G)$ be the largest $m$ for
which the vertices and edges of $K_m$ can be labelled in $\G$ so
that every nonempty vertex set has nonzero weight, where its weight
is the sum of the labels on its vertices and the edges it spans.
With vertex labels alone, the corresponding maximum is
$A_1(\G)=\dd(\G)=\D(\G)-1$, where $\D(\G)$ is the Davenport
constant, the least length of a sequence in $\G$ that guarantees
a nonempty zero-sum subsequence.

\begin{theorem}\label{thm:ramsey}
Let $\G$ be a finite abelian group of exponent $q\ge2$. There is
a constant $N_\G$ such that every graph $G$ of order $n$ with
$q\mid e(G)$ satisfies
\begin{align}
 R(G,\G)&\le n+A_2(\G) &&\text{if }n\ge N_\G,\label{eq:ramsey}\\
 R(G,\G)&\le n+\dd(\G) &&\text{if }\alpha(G)\ge N_\G,\label{eq:alpha}
\end{align}
where $\alpha(G)$ is the independence number of $G$.
For every sufficiently large multiple $n$ of $2q$, equality holds
in \eqref{eq:ramsey} for $K_n$ and in \eqref{eq:alpha} for a
perfect matching on $n$ vertices.
\end{theorem}

When $q$ is a prime power, $A_2(C_q)=2q-2$ and $\dd(C_q)=q-1$.
Thus for each prime power $q\ge3$, Theorem~\ref{thm:ramsey}
gives the bound $R(G,C_q)\le n+2q-2$ for all sufficiently large
$n$ with $q\mid e(G)$, as asked by Caro~\cite[Problem~3.7]{C96}.

We prove Theorems~\ref{thm:vertices} and~\ref{thm:edges} in
Section~\ref{sec:degrees} and Theorem~\ref{thm:ramsey} in
Sections~\ref{sec:selection} and~\ref{sec:ramsey}.

\Needspace{9\baselineskip}
\section{Subgraphs with prescribed degree residues}\label{sec:degrees}

We begin with the degree-sum identity underlying the construction
in Theorem~\ref{thm:vertices}.
Consider an induced bipartite subgraph with parts $U,V$ whose
only edges to the rest of the graph have an endpoint in $U$.
Subtracting the degree sum on $V$ from that on $U$ counts these
edges exactly once. If every vertex of $U\cup V$ is to have
degree one modulo $q$, we must therefore retain at least $q-1$
of the outgoing edges whenever $|U|-|V|=q-1$.

\begin{proof}[Proof of Theorem~\ref{thm:vertices}]
Start with a copy of $K_{q,q}$ and distinguish one of its parts.
We attach $t$ disjoint branches to this common graph. To form
one branch take $q-1$ disjoint copies of $K_{2q-1,q}$ and $q$
further vertices, called centres. Join each centre to one vertex
in the larger part of each of the $q-1$ copies and to one vertex
in the distinguished part of the common graph. In each of these
$q$ graphs use distinct neighbours for the $q$ centres of the
branch. The resulting graph $G$ is bipartite. See
Figure~\ref{fig:branch}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\foreach \x in {0,4.1,8.2}{
  \draw[rounded corners=3pt,black!45,fill=black!2]
    (\x-1.73,-0.27) rectangle (\x+1.73,1.38);
  \foreach \j in {-1,0,1}{
    \fill (\x+0.62*\j,0) circle (2.4pt);
    \draw[black!80,line width=.54pt] (4.1+1.35*\j,3.03) -- (\x+0.62*\j,1.12);
  }
}
\foreach \x in {0,8.2}{
  \foreach \i in {-2,-1,0,1,2}{
    \foreach \j in {-1,0,1}{
      \draw[black!41,line width=.36pt] (\x+0.62*\i,1.12) -- (\x+0.62*\j,0);
    }
    \draw[fill=white] (\x+0.62*\i,1.12) circle (2.4pt);
  }
  \node[below] at (\x,-.32) {\small Private $K_{5,3}$};
}
\foreach \i in {-1,0,1}{
  \foreach \j in {-1,0,1}{
    \draw[black!41,line width=.36pt] (4.1+0.62*\i,1.12) -- (4.1+0.62*\j,0);
  }
  \draw[fill=white] (4.1+0.62*\i,1.12) circle (2.4pt);
  \foreach \x in {0,4.1,8.2}{\fill (\x+0.62*\i,0) circle (2.4pt);}
  \fill (4.1+1.35*\i,3.03) circle (2.8pt);
}
\node[above] at (4.1,3.16) {\small Three centres};
\node[below] at (4.1,-.32) {\small Common $K_{3,3}$};
\end{tikzpicture}
\caption{One branch and the common $K_{3,3}$ for $q=3$.
Each branch has three centres and two private copies of $K_{5,3}$.
Open and filled circles indicate the two parts.}
\label{fig:branch}
\end{figure}

Delete fewer than $q$ vertices of $G$. Each complete bipartite
graph remains connected. Within any one branch the $q$ stars
formed by the centres and their incident edges are vertex-disjoint.
At least one star therefore survives intact, joining all the private
copies to the common graph. Every surviving centre still has a
neighbour. This proves that $G$ is $q$-connected.

Suppose that $H$ has all degrees congruent to one modulo $q$ and
contains every vertex of some branch. In each private copy, with
parts $U,V$ of orders $2q-1,q$, the number of edges of $H$ joining
that copy to the centres is
$$
       \sum_{u\in U}d_H(u)-\sum_{v\in V}d_H(v)
        \equiv |U|-|V|=q-1\pmod q .
$$
Together the private copies require at least $(q-1)^2$ such edges.
But each centre has degree $q$ in $G$ and hence degree exactly one
in $H$. The $q$ centres can supply only $q$ edges, and
$(q-1)^2>q$ for $q\ge3$. Each branch must therefore lose a vertex.
\end{proof}

We now turn to Theorem~\ref{thm:edges}, which concerns the number
of edges we can retain.
Thomassen~\cite[Theorem~1]{Thomassen} proved that in a
$(3q-3)$-edge-connected bipartite graph one can prescribe the
degree of each vertex modulo $q$ in a spanning subgraph whenever
the prescribed sums on the two sides agree modulo $q$. When we
prescribe the same residue at every vertex, it suffices that the
two part sizes be congruent modulo $q$. The following lemma
allows us to achieve this by deleting at most $q-1$ vertices.

\begin{lemma}\label{lem:balance}
Let $k\ge1$ and $q\ge2$. From a $(k+q-1)$-edge-connected
bipartite graph on at least two vertices one can delete at most $q-1$ vertices so that
the remaining graph is $k$-edge-connected and its two parts have
the same size modulo $q$.
\end{lemma}
\begin{proof}
Mader \cite{Mader} proved that a $k$-edge-connected graph of
minimum degree at least $k+1$ has a vertex whose deletion leaves
a $k$-edge-connected graph. Apply this result $q-1$ times.
Before the last deletion the minimum degree is still at least
$(k+q-1)-(q-2)=k+1$.

Let $U,V$ be the original parts, and suppose that $h$ of the
deleted vertices belong to $U$. We may restore any subset of the
deleted vertices. Indeed, a cut separating surviving vertices
already contains at least $k$ edges. Any other nontrivial cut
separates a restored vertex from all its surviving neighbours,
of which it has at least $(k+q-1)-(q-2)=k+1$.
If $i$ vertices of $U$ and $j$ of $V$
are left out, then $i-j$ can take every integer value in the interval
$[-(q-1-h),h]$. These $q$ consecutive integers represent all
residue classes, so we can choose $i-j\equiv |U|-|V|\pmod q$. The resulting part sizes are congruent, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:edges}]
Put $k=3q-3$, $d=k+q-1$ and $C=2d-2=8q-10$. We argue by
induction on $n$. The empty subgraph suffices when $n=1$.
If a cut of size at most $C$ separates $G$ into two nonempty
sets of orders $n_1,n_2$, apply induction to the two induced
subgraphs and take the union of the two subgraphs so obtained. Counting the cut
edges, we have lost at most
$$
                 C(n_1-1)+C(n_2-1)+C=C(n-1)
$$
edges. We may therefore assume that every nontrivial cut has
size at least $2d-1$.

Let $F$ be the spanning bipartite graph formed by the edges of
a maximum cut of $G$. For every $S\subseteq V(G)$, at least half
the edges joining $S$ to its complement belong to $F$, since
otherwise moving all vertices of $S$ to the opposite side would
increase the cut. Thus $F$ is $d$-edge-connected.
Lemma~\ref{lem:balance} gives a set $W$ of at least $n-q+1$
vertices such that $F[W]$ is $k$-edge-connected and its part sizes
are congruent modulo $q$. By Thomassen's theorem, $F[W]$ has a
spanning subgraph with degree $a$ modulo $q$ at every vertex.

We now use Caro's observation following Theorem~6 of~\cite{C92}.
Among the spanning subgraphs of $G[W]$ with every degree congruent
to $a$ modulo $q$, choose one, say $H$, with the most edges.
If the unused edges of $G[W]$ contained a nonempty set with all
degrees divisible by $q$, we could add it to $H$. Hence by
Hasanvand \cite[Theorem~6.8]{Hasanvand} at most
$(4q-6)(|W|-1)$ edges of $G[W]$ remain unused. At most $q-1$
vertices lie outside $W$, so
$$
 e(G)-e(H)\le (q-1)(n-1)+(4q-6)(n-1)
             =(5q-7)(n-1)\le C(n-1).
$$
This completes the induction.
\end{proof}

\section{Zero sums of prescribed size}\label{sec:selection}

Suppose we are extending a partial embedding of $G$ by adding a
set of vertices with the same neighbours in the part already
embedded. The edges to the old vertices contribute one term for
each new vertex. If the new vertices form a clique, there is a
further term for each pair. This explains the two
constants in Theorem~\ref{thm:ramsey}.

Write $\G$ for a finite abelian group of exponent $q\ge2$.
On a finite set $V$ consider a function
\begin{equation}\label{eq:polynomial}
 f(U)=\sum_{v\in U}b_v+\sum_{\{u,v\}\subseteq U}a_{uv},
 \qquad U\subseteq V,
\end{equation}
where the coefficients are in $\G$ and $a_{uv}=a_{vu}$.
We identify sets with their indicator vectors, so that $f$ is a
multilinear polynomial of degree at most two with zero constant
term. We call it linear if all $a_{uv}$ vanish. For $b=1,2$,
$A_b(\G)$ is the largest $|V|$ for which some such $f$ of degree
at most $b$ has $\varnothing$ as its only zero.

Clearly $A_1(\G)\le A_2(\G)$, since we may take all pair labels
to be zero. Both maxima are finite. Indeed, for $|V|$ large, the pigeonhole
principle and Ramsey's theorem give $2q$ vertices with a common
vertex label $b_0$ and a common pair label $a_0$. Their weight is
$2q b_0+\binom{2q}{2}a_0=0$. We put $A_b(\{0\})=0$. For any
subgroup $B\le\G$ we have
\begin{equation}\label{eq:quotient}
                        A_b(\G/B)\le A_b(\G),
\end{equation}
since a nonempty zero of a lift of \eqref{eq:polynomial} to $\G$
would also be a zero of the original polynomial over $\G/B$.

By definition, a polynomial of degree at most $b$ as above has
a nonempty zero as soon as $|V|>A_b(\G)$. In the embedding
argument of Section~\ref{sec:ramsey}, we shall need a zero of
prescribed size that leaves exactly $A_b(\G)$ indices unused.
For linear polynomials this follows from a theorem of
Gao~\cite{Gao} (see also~\cite[Eq.~(1)]{ZW}). We give a proof
covering both degrees. We use multiples $\ell$ of $2q$ so that
both $\ell$ and $\binom{\ell}{2}$ are divisible by $q$.

\begin{lemma}\label{lem:selection}
Let $b\in\{1,2\}$ and $s=A_b(\G)$. For every sufficiently large
multiple $\ell$ of $2q$, every polynomial of the form
\eqref{eq:polynomial} of degree at most $b$ on $\ell+s$ indices
has a zero of size $\ell$.
\end{lemma}

\begin{proof}
Let $|V|=\ell+s$. Choose a largest $U\subseteq V$ such that
$f(U)=0$ and $2q\mid |U|$.
The empty set is an admissible choice. Put $X=V\setminus U$. By
maximality, the polynomial
$$
  Y\longmapsto \big(f(U\cup Y),\,|Y|\bmod 2q\big),
  \qquad Y\subseteq X,
$$
has no nonempty zero. Consequently $|X|\le A_b(\G\oplus C_{2q})$
is bounded independently of $\ell$, and $|X|\equiv s\pmod{2q}$.

Our aim is to delete exactly $s$ indices from $V$. We shall choose
some of them in $X$ and make up the difference from a set $W\subseteq U$
on which the effect of deletion depends only on the number deleted.
To find $W$, put
$$
                 \rho_w=b_w+\sum_{v\in V\setminus\{w\}}a_{wv}.
$$
This is the contribution lost on deleting $w$ from $V$. For $w\in U$
the tuple $(\rho_w,(a_{wi})_{i\in X})$ takes at most
$|\G|^{1+|X|}$ values. Thus some value occurs at least
$|U|/|\G|^{1+|X|}$ times, a quantity tending to infinity with $\ell$.
Applying Ramsey's theorem to the pair labels
among these indices gives a set $W\subseteq U$ of size at least
$\max\{s,2\}$ such that
$$
 \rho_w=\rho,\qquad a_{wi}=c_i\quad(i\in X),\qquad
 a_{ww'}=a\quad(w,w'\in W,\ w\ne w').
$$

For $Y\subseteq X$ put $u=s-|Y|$ and consider
\begin{equation}\label{eq:deletion}
 P(Y)=f(V\setminus Y)-u\left(\rho-\sum_{i\in Y}c_i\right)
                       +\binom u2a .
\end{equation}
When $|Y|\le s$, this is the value of $f$ after deleting $Y$
and any $u$ indices of $W$. The last term restores the contribution
of pairs subtracted twice. The formula is useful even when $u<0$.
Indeed, with $\binom u2=u(u-1)/2$ for every integer $u$, the identity
$$
   \binom{s-|Y|}{2}=\binom{s}{2}-(s-1)|Y|+\binom{|Y|}{2}
$$
expresses the coefficient of $a$ as an integer polynomial of
degree at most two, since $\binom{|Y|}{2}=\sum_{i<j}x_ix_j$
for the indicators of $Y$ in any ordering of $X$. In the other terms we
substitute $1-x_i$ for a complemented indicator and use
$x_i^2=x_i$. Thus $P$ has degree at most two, without any division
in $\G$. For $b=1$ all $c_i$ and $a$ vanish, so $P$ is affine.

At $Y=X$ we have $2q\mid u$, whence both $u$ and $\binom u2$ are
multiples of $q$. In particular $P(X)=f(U)=0$. Choose an
inclusion-minimal $Y\subseteq X$ with $P(Y)=0$. The polynomial
$Z\mapsto P(Y\setminus Z)$ on subsets of $Y$ has degree at most
$b$, constant term $P(Y)=0$, and no nonempty zero. Hence
$|Y|\le A_b(\G)=s$, and the deletion
described in \eqref{eq:deletion} leaves exactly $\ell$ indices of
weight zero.
\end{proof}

We next show that neither additive constant in
Theorem~\ref{thm:ramsey} can be reduced. In both constructions
we assume that $2q\mid n$.

For the clique, take $s=A_2(\G)$ special vertices and choose
coefficients on them as in \eqref{eq:polynomial} so that no
nonempty set has weight zero. Add $n-1$ vertices and extend the
coefficients by zero. Label the edge $uv$ of the resulting complete
graph by
$$
                         a_{uv}-b_u-b_v .
$$
For any $n$-set $L$, let $U$ be the set of all special vertices
in $L$. Then $U$ is nonempty. Each vertex label is subtracted
$n-1$ times, so the sum of the edge labels on $L$ is
$$
   \sum_{\{u,v\}\subseteq U}a_{uv}-(n-1)\sum_{v\in U}b_v
           = f(U)\ne0.
$$
Thus $R(K_n,\G)\ge n+A_2(\G)$.

In 1991, Caro~\cite{CDelta} proved that
$R(\tfrac n2 K_2,C_q)=n+q-1$ whenever $2q\mid n$. This equality
also follows from Zhang and Wang~\cite[Theorem~1.2]{ZW} by taking
the uniformity to be two and the common intersection to be empty.
For arbitrary $\G$, we use their lower-bound
construction~\cite[Lemma~2.6]{ZW}.
Label $\dd(\G)$ vertices by a sequence
with no nonempty zero-sum subsequence and $n-1$ further vertices
by zero. Give each edge the sum of the labels at its ends. A matching
covering $n$ vertices counts each of their labels once and must
cover at least one vertex of the sequence. Its weight is therefore
nonzero. This proves $R(\tfrac n2 K_2,\G)\ge n+\dd(\G)$.

For completeness, $A_1(C_q)=q-1$ by the usual partial sums
argument, with equality witnessed by $q-1$ copies of $1$.
The polynomial
$$
                  \sum_{i=1}^{q-1}(x_i+y_i-x_i y_i)
                  \quad\text{over }C_q
$$
counts the pairs with at least one coordinate equal to one.
It gives $A_2(C_q)\ge 2q-2$. When $q$ is a prime power the
reverse inequality is the degree-two case of the Baker--Schmidt
theorem \cite[Theorem~2.2]{AC}, applied to an integer lift of
\eqref{eq:polynomial} with constant term zero.

\section{Embedding a graph with weight zero}\label{sec:ramsey}

It remains to prove the upper bounds in Theorem~\ref{thm:ramsey}.
We call two vertices of $G$ \emph{twins} if they have the same
neighbours outside the pair. Equivalently, interchanging the two
vertices is an automorphism of $G$. The twin classes partition
$V(G)$. Each class induces a clique or an independent set, and
between two distinct classes either all edges or no edges are
present.

The proof depends on how many twin classes $G$ has. If there are
few, we can embed almost all of $G$ one class at a time by
Lemma~\ref{lem:selection}. If there are many, we can find pairs
of vertices whose images can be interchanged to alter the weight
of an embedding.

We first show how to choose these pairs so that interchanges on
different quadruples have independent effects on the weight.
Write $\varepsilon_{uv}=1$ if $uv\in E(G)$ and $\varepsilon_{uv}=0$
otherwise.

\begin{lemma}\label{lem:pairs}
Fix integers $r,L\ge1$ and $h\ge0$. Let $W\subseteq V(G)$ have
at most $h$ vertices and colour $V(G)\setminus W$ with at most
$r$ colours. If $G$ has sufficiently many twin classes in terms of
$r,L,h$, there are $L$ pairwise disjoint ordered quadruples
$(u,v,w,z)$ outside $W$, in a specified order, with the following
properties.
\begin{enumerate}
\item[\rm(i)] The ordered list of colours is the same for every
quadruple and has the form $(i,i,j,j)$, possibly with $i=j$.
\item[\rm(ii)] Within each of the pairs $(u,v)$ and $(w,z)$,
the two vertices have identical adjacencies to $W$ and to every
vertex of every earlier quadruple.
\item[\rm(iii)] For each quadruple,
$$
       \varepsilon_{uw}-\varepsilon_{uz}
       -\varepsilon_{vw}+\varepsilon_{vz}=1 .
$$
\end{enumerate}
\end{lemma}

\begin{proof}
Let $M$ consist of $W$ and the vertices already chosen. Refine the
colour of each remaining vertex by its adjacencies to $M$. Choose
a set $Z$ containing one representative of each refined colour.
Outside $M\cup Z$, choose $u,v$ in different twin classes having
the same refined colour and identical adjacencies to $Z$. This is
possible since $|Z|\le r2^{|M|}$. Indeed, if $G$ has $\tau$ twin
classes, at least $\tau-|M|-|Z|$ of them meet the remaining set.
Choose one vertex there from each such class. For large $\tau$
their number exceeds the $r2^{|M|+|Z|}$ possible choices of the
data just prescribed.

Since $u$ and $v$ are not twins, some $w\notin\{u,v\}$ is adjacent
to exactly one of them. It lies outside $M\cup Z$. Interchanging
$u,v$ if necessary, we may assume that $uw$ is an edge. Let $z\in Z$ represent the
refined colour of $w$. Since $u$ and $v$ agree at $z$, the four
vertices satisfy (ii) and (iii).

Keep the quadruple and repeat the construction. We need only
$r^2(L-1)+1$ steps, so throughout the argument $|M|$ is bounded
in terms of $r,L,h$. Some $L$ quadruples have the same ordered
list of original colours. Their original order preserves (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ramsey}]
It suffices to prove the two upper bounds with possibly different
thresholds, since we can take $N_\G$ to be their maximum.
Suppose one of the bounds fails for arbitrarily large values of
the corresponding parameter, with $\G$ fixed.
For \eqref{eq:ramsey} take $b=2$ and a sequence of counterexamples
with $n\to\infty$. For \eqref{eq:alpha} take $b=1$ and a sequence
with $\alpha(G)\to\infty$. In either case put $s=A_b(\G)$.
Thus $q\mid e(G)$ and there is a labelling $\lambda$ of the edges
of a complete graph on $n+s$ vertices for which no embedding of
$G$ has weight zero. We call this complete graph the host and
write $\lambda_{xy}$ for the label of $xy$. All bounds in the
proof are uniform along the sequence under consideration.

Passing to a subsequence, we may assume that the number of twin
classes is bounded or tends to infinity.

Suppose first that the number of twin classes is bounded.
Passing to a further subsequence, we may number the classes
so that their number is fixed, each is always a clique or always
independent, and each size stays bounded or tends to infinity.
Keep all vertices of the bounded classes. From each growing class
of size $m$ keep just $m\bmod 2q$ vertices, taking the residue
between $0$ and $2q-1$. The resulting induced subgraph $G_0$ has
bounded order and
$$
                         e(G_0)\equiv e(G)\equiv0\pmod q,
$$
since both $m$ and $\binom m2$ modulo $q$ are unchanged on
subtracting $2q$ from $m$. By Ramsey's theorem we can embed
$G_0$ in a monochromatic clique in the host. This embedding has
weight zero.

Now restore the growing classes in turn. Suppose that $\ell$
vertices of a class remain to be placed. They have a common set
of neighbours among the vertices already placed. Let $D$ be the
set of images of these neighbours. If the new images form a set
$U$ of unused host vertices, the added weight is
$$
       \sum_{x\in U}\sum_{y\in D}\lambda_{xy}
              +\eta\sum_{\{x,y\}\subseteq U}\lambda_{xy},
$$
where $\eta=1$ for a clique class and $\eta=0$ for an independent
class. Since $\ell$ is a multiple of $2q$ tending to infinity,
we can apply Lemma~\ref{lem:selection} to any
$\ell+A_{1+\eta}(\G)$ unused host vertices to add weight zero.

For $b=2$ at least $\ell+A_2(\G)$ vertices are available at each
step. For $b=1$ some growing class must be independent, since
$\alpha(G)\to\infty$. Leave one such class until last. Its
unplaced vertices eventually number at least $A_2(\G)-A_1(\G)$,
so at each earlier step at least $\ell+A_2(\G)$ vertices are
available. The last step requires only $\ell+A_1(\G)$ vertices.
This gives a zero-sum copy in either case.

\Needspace{10\baselineskip}
Suppose henceforth that the number of twin classes tends to
infinity. We first find a subgroup
$B\le\G$ for which the labels modulo $B$ have a simple form on
all but a bounded number of host vertices. We use this form to
embed $G$ with weight in $B$. The choice of $B$ will then allow
us to cancel that weight by interchanging images. Related
four-vertex interchanges occur in Chi and He \cite{CH}.
The use of vertex labels in a quotient and of interchanges to
generate the subgroup is closely related to Eriksson's argument
for cycles and $2$-factors \cite{Eriksson}.

To define $B$, we associate with any four distinct host vertices
the difference
$$
 \Delta(x,x';y,y')=
 \lambda_{xy}-\lambda_{xy'}-\lambda_{x'y}+\lambda_{x'y'}.
$$
For each nonzero $g\in\G$ consider the maximum number of pairwise
disjoint ordered quadruples with $\Delta=g$. As $\G$ is finite,
we may pass to a subsequence on which each of these numbers either
stays bounded or tends to infinity. Let $S$ be the set of values
$g$ for which it tends to infinity and let $B=\langle S\rangle$.

For each nonzero $g\notin S$ take a maximal disjoint family of
quadruples with $\Delta=g$, and let $X$ be the union of all their
vertices. Then $|X|$ is bounded. Call the vertices outside $X$
ordinary. By maximality every difference on ordinary vertices
belongs to $B$. For each $g\in S$ there are still arbitrarily many
disjoint quadruples of ordinary vertices with difference $g$, since
deleting $X$ destroys at most $|X|$ members of any disjoint family.

Write $\bar\lambda$ for the labels in $\G/B$. On the ordinary
vertices we have
\begin{equation}\label{eq:add}
                 \bar\lambda_{xy}=c+a_x+a_y\qquad(x\ne y)
\end{equation}
for some $c,a_x\in\G/B$. Indeed, fix an ordinary vertex $o$ and
put $a_o=0$. For $x\ne o$ take
$a_x=\bar\lambda_{xz}-\bar\lambda_{oz}$, which is independent of
the ordinary vertex $z\notin\{o,x\}$ because all differences vanish
in the quotient. For distinct $x,y\ne o$, taking $z=y$ in
the definition of $a_x$ and $z=x$ in that of $a_y$ gives
$\bar\lambda_{ox}-a_x=\bar\lambda_{oy}-a_y$ by symmetry.
Taking $c$ to be this common value proves \eqref{eq:add}.

We now reserve quadruples for the interchanges that will allow
us to change the weight within $B$. To this end, group ordinary
vertices into types according to the tuple
$$
                     \big(a_x,(\bar\lambda_{xt})_{t\in X}\big).
$$
The number of types is bounded. Choose a most frequent type $P$,
which accounts for at least a fixed positive proportion of the host.
For a type $Q$ write $a_Q$ for its first coordinate.

For each $g\in S$ reserve $|\G|$ disjoint ordinary quadruples
with $\Delta=g$ and the same ordered list of four types. Treat the
elements of $S$ in turn. The vertices already reserved meet only
boundedly many members of any disjoint family. Among the remaining
quadruples with difference $g$, the pigeonhole principle gives
the required number with the same list of types. The number $|\G|$ serves
two purposes. It is a multiple of $q$, and it gives at least
$|B|$ opportunities to change the weight for each generator of $B$.

We next set aside a bounded number of vertices so that the
remaining unreserved vertices of each type other than $P$ can be
used in groups of $q$. Start with $T=X$. For each type $Q\ne P$ with $m_Q$ unreserved vertices,
move $m_Q\bmod q$ of them into $T$. Thus $|T|$ remains bounded and
the number left of each such type is divisible by $q$. For $t\in T$
and each type $Q$ occurring outside $T$, let $\lambda_{tQ}^*$ be
the common quotient label from $t$ to those vertices of type $Q$. For $t\in X$ this is part of the definition
of a type, and for $t\in T\setminus X$ it follows from \eqref{eq:add}.

We next choose which vertices of $T$ to use. We can leave only
$s$ vertices of the host unused, while $T$ may be larger.
Choose distinct vertices $W=\{w_t:t\in T\}$ of $G$,
taking $W$ independent if $b=1$. This is possible since in that
case $\alpha(G)\to\infty$.

To compute in the quotient, temporarily assign type $P$ to
every vertex of $G$, disregarding the available number of images.
Every edge has label $\lambda_{PP}^*=c+2a_P$, so the total is
zero since $q\mid e(G)$. For $Y\subseteq T$ assign $w_t$ the actual image $t$ for
each $t\in Y$ and leave the other assignments unchanged.
The new weight in $\G/B$ is
\begin{align*}
 F(Y)={}&\sum_{t\in Y}d_G(w_t)(\lambda_{tP}^*-\lambda_{PP}^*)\\
 &+\sum_{\substack{\{t,u\}\subseteq Y\\ w_t w_u\in E(G)}}
   (\bar\lambda_{tu}-\lambda_{tP}^*-\lambda_{uP}^*+\lambda_{PP}^*).
\end{align*}
The second sum corrects for edges whose two ends were reassigned.
It vanishes if $W$ is independent. Thus $F$ has degree at most $b$.

Since $F(\varnothing)=0$, we may choose an inclusion-maximal
$Y\subseteq T$ with $F(Y)=0$. If we could add a nonempty subset
of $T\setminus Y$ without changing the weight, this would contradict
maximality. Thus $Z\mapsto F(Y\cup Z)$ has only the empty set
as a zero on $T\setminus Y$. By \eqref{eq:quotient},
\begin{equation}\label{eq:omitted}
                      |T\setminus Y|\le A_b(\G/B)\le s.
\end{equation}
We use precisely the vertices of $Y$ from $T$. The other vertices
of $W$ keep type $P$.

We shall complete the embedding without changing its weight
modulo $B$.
For $v\notin W$ its \emph{profile} consists of $d_G(v)\bmod q$
and its adjacencies to $W$. To see why these are the relevant
data, put $W_Y=\{w_t:t\in Y\}$. Replacing type $P$ by $Q$ at
$v$ changes the quotient weight by
\begin{equation}\label{eq:profile}
 \big(d_G(v)-|N_G(v)\cap W_Y|\big)(a_Q-a_P)
      +\sum_{\substack{t\in Y\\ w_t\sim v}}
                   (\lambda_{tQ}^*-\lambda_{tP}^*).
\end{equation}
The first term accounts for neighbours outside $W_Y$ and
the second for neighbours in $W_Y$. By \eqref{eq:add} these changes add
even if both ends of an edge are assigned new types. In particular,
assigning the same type to $q$ vertices of the same profile has
total effect zero in the quotient.

There are at most $r=q\cdot 2^{|W|}$ profiles. If $S\ne\varnothing$,
apply Lemma~\ref{lem:pairs} with profiles as colours and
$L=|S|\,|\G|$. This is possible since $r,L,|W|$ are bounded and
the number of twin classes tends to infinity. Match the resulting
quadruples of $G$ to the reserved host quadruples, respecting the
order of the four entries. For each $g\in S$ and each position,
the $|\G|$ assignments have the same type and profile, so their
contributions in \eqref{eq:profile} sum to zero. If $S$ is empty,
put $L=0$ and omit this step.

Among the unreserved host vertices outside $T$, let $p$ count
those of type $P$ and $m$ those of all other types. Thus
$p+m=n+s-|T|-4L$. Exactly
$$
             n-|W|-4L=m+p-s
$$
vertices of $G$ lie outside both $W$ and the chosen quadruples.
Group them by profile into disjoint sets of size $q$, leaving at
most $r(q-1)$ vertices ungrouped. Since $P$ accounts for a fixed
positive proportion of the host and only boundedly many vertices
were reserved, $p-s\ge r(q-1)$ for large $n$. Thus the groups
cover at least $m$ vertices. Each type other than $P$ occurs a
multiple of $q$ times among the $m$ host vertices. Assign all of
them to $m/q$ groups, using one type per group. By \eqref{eq:profile}
this does not change the weight modulo $B$.

The remaining vertices of $G$, including $W\setminus W_Y$, need
$$
                          p-s+|T\setminus Y|\le p
$$
images of type $P$, by \eqref{eq:omitted}. We can therefore
choose these images distinctly. The completed embedding has
weight zero in the quotient, hence weight in $B$.

It remains to cancel this weight by interchanging images.
For each quadruple $(u,v,w,z)$ furnished by Lemma~\ref{lem:pairs}
we can interchange the images of $u,v$, those of $w,z$, or both.
Let $C_j$ be the set of possible changes in weight in $\G$ for
the $j$th quadruple alone, including zero for no interchange.
Within each pair the profiles agree, so interchanging their types
preserves the sum of the contributions in \eqref{eq:profile}.
Thus $C_j\subseteq B$.

The changes from distinct quadruples add independently. Indeed,
each vertex in an earlier quadruple is adjacent to both vertices
of a later pair or to neither. Interchanging that pair therefore
preserves the sum on edges to the earlier quadruple, whatever
images are used there. Thus the set of all attainable changes is
the sumset $C=\sum_j C_j$. If $S=\varnothing$, the empty sum is
$\{0\}=B$ and the embedding already has weight zero.

Suppose that the images of $(u,v,w,z)$ are $(x,x',y,y')$, reserved
for $g\in S$. Denote by $\delta_1,\delta_2$ the changes from the
two single interchanges and by $\delta_{12}$ the change from
making both. Only edges between the two pairs contribute to the
difference
$$
 \delta_{12}-\delta_1-\delta_2
    =(\varepsilon_{uw}-\varepsilon_{uz}-\varepsilon_{vw}
         +\varepsilon_{vz})\,\Delta(x,x';y,y')=g,
$$
where we used Lemma~\ref{lem:pairs}(iii).

\Needspace{11\baselineskip}
We claim that $C=B$. Add the sets $C_j$ successively, starting
with $\{0\}$. Each contains zero, so the partial sumsets grow
by inclusion and can increase strictly at most $|B|-1$ times.
For each $g\in S$ there are $|\G|\ge|B|$ quadruples reserved
for $g$. At least one of their sets $C_j$ therefore leaves the
current sumset $D$ unchanged. Then $D+c=D$ for every $c\in C_j$,
by finiteness. In particular, $D$ is invariant under translation
by $\delta_{12}-\delta_1-\delta_2=g$. This invariance persists
when we add the remaining sets. Since $S$ generates $B$ and
$0\in C\subseteq B$, the claim follows.

We can now cancel the weight of the embedding, contrary to our
choice of the labelling. This proves both upper bounds. The
clique and matching constructions in Section~\ref{sec:selection}
give equality for the stated orders, since a perfect matching on
$n$ vertices has independence number $n/2$.
\end{proof}

\bigskip
\section*{Acknowledgement}
This work is supported by the National Natural Science Foundation of China,
grant no. 12371335.

\section*{Declaration of generative AI and AI-assisted technologies}
During the preparation of this manuscript, the authors used a large language model to assist with mathematical exploration, verification of arguments, organization, and language editing. The authors take responsibility for all mathematical statements, proofs, references, and the final text.

\end{document}